\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=26mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Peiwei Wu, Qian Peng},
  pdftitle={PPT states of maximal Schmidt number d in d x N(d) for every d >= 3},
  pdfsubject={Bipartite entanglement and indecomposable positive maps (v1.1.1)},
  pdfkeywords={Schmidt number, positive partial transpose, block positivity}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\MP}{M_{\mathrm{PPT}}}
\newcommand{\Nmin}{N_{\min}}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Jset}{\mathcal J}
\newcommand{\Lset}{\mathcal L}
\newcommand{\Av}{\operatorname{Av}}
\DeclareMathOperator{\SN}{SN}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\id}{id}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1.8em}\bfseries PPT states of maximal Schmidt number \(d\)\\[3pt]
in \(d\times N(d)\) for every \(d\ge 3\)}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For each integer \(d\ge3\) we give an explicit finite threshold \(N(d)\).
For every \(n\ge N(d)\) we construct a rational state on
\(\C^d\otimes\C^n\) with positive partial transpose (PPT).
The state has Schmidt number \(d\) and its partial transpose has
Schmidt number two, giving the largest possible gap \(d-2\).
For \(n\ge2N(d)\) every ordered pair in \(\{2,\ldots,d\}^2\) occurs.
The construction exploits a row relation common to all columns of a
rank-deficient matrix. By sharing boundary values in a weighted
recurrence, we obtain a rational indecomposable witness that is strictly
\((d-1)\)-block-positive. After partial transposition the same sharing
gives a small perturbation of a separable operator.
Separate integer certificates give \(N(3)=66\) and \(N(4)=2184\).
We prove that \(66\) is minimal within a specified family of shifted
simplices over a range of parameters.
\end{abstract}
\setlength{\abovedisplayskip}{9pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{9pt plus 2pt minus 2pt}

\section{The rectangular problem}\label{sec:intro}

Can a state with positive partial transpose (PPT) have Schmidt number
as large as the smaller local dimension? For \(3\le d\le n\), let
\(\MP(d,n)\) be the maximum Schmidt number of a PPT state on
\(\C^d\otimes\C^n\). Every vector has Schmidt rank at most \(d\), so
\(\MP(d,n)\le d\). Write
\[
 \Nmin(d)=\min\{n\ge d:\MP(d,n)=d\},
\]
for the least second dimension giving equality, with \(\min\varnothing=\infty\).
We give a sufficient threshold \(N(d)\), not necessarily \(\Nmin(d)\).

\begin{theorem}\label{thm:all}
For each integer \(d\ge3\) and every \(n\ge N(d)\) there is a rational
PPT state \(\rho\) on \(\C^d\otimes\C^n\) with
\[
                 \bigl(\SN(\rho),\SN(\rho^\Gamma)\bigr)=(d,2).
\]
There is a rational Hermitian indecomposable witness \(W\) which is
strictly \((d-1)\)-block-positive and satisfies \(\Tr(W\rho)<0\).
One may take both \(\rho\) and \(\rho^\Gamma\) positive definite.
\end{theorem}

Here \(\Gamma\) transposes the first factor. It preserves separability
in both directions, so the two Schmidt numbers are either both one
or both at least two. Thus the gap \(d-2\) is sharp.

\paragraph{An explicit threshold.}
Put \(H_0=10^5d^3\). Start with \(N=H_0\) and \(K=4H_0(H_0+1)\).
Perform \(d-2\) updates, using the old \(N,K\) on the right,
\begin{equation}\label{eq:rec}
\begin{aligned}
 H&=10^5d^3(N+1)(K+1), & J&=H^{20},\\
 L_*&=4H^{21(J-1)}, & M&=H^2L_*^2,\\
 N'&=NM, & K'&=H^{24}L_*^2 .
\end{aligned}
\end{equation}
Set \(N(d)=((d-1)^2+1)N\) at the end.
Each coordinate after the first requires several scales to handle
nearly cancelling coefficients.

\begin{theorem}\label{thm:finite}
Theorem~\ref{thm:all} holds with the smaller thresholds \(N(3)=66\)
and \(N(4)=2184\). Before adding a multiple of the identity, the
unnormalized states \(R\) and witnesses \(W\) of Section~\ref{sec:finite}
have the following data. The last column gives open intervals.
\[
\begin{array}{c@{\qquad}r@{\qquad}r@{\qquad}c}
\toprule
 d\times n & \rank R & \rank R^\Gamma & \Tr(WR)\\
\midrule
 3\times66   &72 &198 &(-292,-291)\\
 4\times2184 &2247&8736&(-1758,-1757)\\
\bottomrule
\end{array}
\]
For the three-row family of Section~\ref{sec:finite} with its specified
boundary identification, fix real parameters satisfying
\begin{equation}\label{eq:family}
 \begin{gathered}
 T\ge10^{20},\qquad q>1,\qquad 396/T<1-q^{-4},\\
 4614313q^4+16142026q^8<20785667 .
 \end{gathered}
\end{equation}
Among all integers \(k,C\ge1\), the least second dimension attaining
Schmidt number three in this family is \(66\).
\end{theorem}

The last inequality holds at \(q=1.000198\) and fails at \(1.000199\)
by integer substitution. Its left side is strictly increasing.
In particular~\eqref{eq:family} includes \(q=1+10^{-6}\) and every
\(T\ge10^{20}\). The last inequality specifies the sign of one witness.
We do not assert necessity of these parameter conditions or determine
the unrestricted minimum \(\Nmin(3)\).

\subsection{Comparison with previous bounds}

Johnston and Lovitz~\cite[Theorem~1 and Corollary~3]{JL} proved
\begin{equation}\label{eq:jl}
 \MP(d,n)\ \ge\
 \left\lceil\frac{d+n-\sqrt{(n-d)^2+4(d+n-1)}}{2}\right\rceil .
\end{equation}
For \(n\ge3d-4\) the right side is \(d-1\). It never reaches \(d\):
the radicand exceeds \((n-d+2)^2\) by \(8(d-1)\).
Why is the last unit elusive? Their dimension count rules out a spanning
set of vectors of Schmidt rank at most \(r\) when \(d+n-1<(d-r)(n-r)\).
At \(r=d-1\) the right side is only \(n-d+1\). In fact, vectors of rank
less than \(d\) always span the range of a PPT state~\cite[Theorem~IV.3]{Neko}.

Here is a short argument in the case needed for our examples,
\(R^\Gamma\succ0\). Then \(\ker R\) contains no nonzero product vector,
since conjugation of the first factor would give one in \(\ker R^\Gamma\).
On the matrix space \(\mathcal S=\operatorname{ran}R\) every map
\(L_a\colon X\mapsto a^{\mathsf T}X\), \(a\ne0\), is therefore onto
\(\C^{1\times n}\). Indeed an annihilator of its image would give a
product vector orthogonal to \(\mathcal S\).
A linear functional vanishing on the rank-deficient matrices in
\(\mathcal S\) factors uniquely as \(L_a(\cdot)b(a)\) for every \(a\ne0\).
Inverting a nonsingular minor locally shows that \(b(a)\) is holomorphic.
For the first two coordinate vectors \(e_0,e_1\), the function
\(b(e_0+te_1)\) is entire in \(t\). By uniqueness it equals
\(t^{-1}b(e_1+t^{-1}e_0)\) for \(t\ne0\), so it tends to zero at infinity.
Liouville's theorem gives \(b(e_0)=0\), and the functional is zero.
We must therefore distinguish spanning the range from decomposing the
state. We ask whether projectors onto low-rank vectors can reproduce
the prescribed diagonal entries with nonnegative coefficients.

For a qutrit, Krebs and Gachechiladze~\cite[p.~2 of the preprint]{KG}
asked whether Schmidt number three occurs for a PPT state in
\(3\times n\). Their examples included \(5\times5\) and \(4\times12\).
In earlier work~\cite[Theorem~1]{WP} we obtained Schmidt number three
for all \(n\ge1524\), using a common row relation on overlapping hexagons.
Here \(66\) suffices. Embedding the qutrit example in a larger space
preserves its Schmidt number. To reach \(d\) we need a new estimate
with \(d-1\) incoming faces.

The square problem has different quantifiers. Conjecture~II.1
of Christandl, M\"uller-Hermes and Wolf~\cite{CMW} concerns maps
\(M_d\to M_d\). Yang, Leung and Tang~\cite[Theorem~3.2]{YLT} proved
that every \(2\)-positive map \(M_3\to M_3\) is decomposable, giving
\(\MP(3,3)\le2\). In dimension four the upper bound
of Diebra, Romero-Pallej\`a and Sanpera~\cite[Theorem~I]{DRS}
and Lee~\cite[Theorem~1]{Lee} matches Singh's construction
\cite[Theorem~1]{Singh}, giving \(\MP(4,4)=3\).
The preprints~\cite[Theorem~1]{Kon} and~\cite[Theorem~2]{Zhang}
report the upper bound \(d-1\) in all square dimensions \(d\ge2\).

For \(3\times4\), Krebs and Gachechiladze~\cite[Observation~3]{KG2}
give an upper bound of two under a product-vector kernel hypothesis.
Zhang~\cite[Theorem~1]{Zhang} reports \(\MP(3,4)=2\) without that hypothesis.
Assuming this result, the \(3\times3\) and \(3\times4\) bounds together give
\(\Nmin(3)\ge5\). Our upper bound \(\Nmin(3)\le66\) is unconditional;
the minimum in Theorem~\ref{thm:finite} concerns only the stated family.
For the proposed \(M_3\to M_4\) maps of Winda~\cite{Winda},
see the rank-two test in~\cite[Section~VI]{Neko} and~\cite{WP}.
Our proofs use none of these exclusions.

Huber, Lami, Lancien and M\"uller-Hermes~\cite[Theorems~III.4 and V.3]{HLLM}
showed that the Schmidt numbers before and after partial transposition
can differ by an unbounded amount, whereas invariance under transposition
on the smaller factor implies \(\SN(\rho)\le d-1\).
Park~\cite[Corollary~4.5 and its proof]{Park} obtained the pair
\((s,2)\) in \(2s\times2s\) for \(s\ge2\).
Here the smaller local dimension itself is \(s\) for every \(s\ge3\).

\subsection{Why the same construction gives both extremes}

A matrix of rank less than \(d\) satisfies a single row relation in
\emph{every} column. We group the columns so that this relation becomes
a recurrence on a box. Constant solutions force each incoming face to
cost at least the interior mass. Our estimate approaches this lower
bound on all \(d-1\) faces simultaneously.

To make the total boundary cost smaller than the interior mass, we
share values between groups. In group \(c\) we scale row \(i\) by
\(T^{ci}\) and identify boundary values only at equal times \(c+i\).
At most one occurrence of each shared value then has a large coefficient
in the normalized relation. After partial transposition the same powers
of \(T\) suppress the couplings between groups, leaving a perturbation
of a separable operator.

\subsection{The separation test}

Identify a complex \(d\times n\) matrix \(X\) with
\(\ket X=\sum_{i,p}X_{ip}\ket{i,p}\) in the given product basis.
Its Schmidt rank is \(\rank X\). Write \([X]=\ket X\bra X\).
For a positive semidefinite operator \(R\), the condition
\(\SN(R)\le r\) means that \(R\) is a finite sum of \([X]\) with
\(\rank X\le r\)~\cite{TH}. A state has trace one. We write
\(M_j\) for the complex \(j\times j\) matrices and
\(\|\cdot\|_F\) for the Frobenius norm.
We seek real symmetric matrices \(R,W\), rational for the explicit
choices in our existence theorems, satisfying
\begin{equation}\label{eq:goal}
 R\succeq0,\quad R^\Gamma\succ0,\quad \SN(R^\Gamma)\le2,\quad
 \bra XW\ket X>0\ (0<\rank X<d),\quad \Tr(WR)<0 .
\end{equation}
The fourth condition is strict \((d-1)\)-block positivity. By linearity
the last two imply \(\SN(R)=d\), hence the state \(\rho=R/\Tr R\) is
entangled and has the same Schmidt number. Its partial transpose
must be entangled as well, so its Schmidt number is exactly two.
If \(W=P+Q^\Gamma\) with \(P,Q\succeq0\), then
\(\Tr(WR)=\Tr(PR)+\Tr(QR^\Gamma)\ge0\). Thus \(W\) is indecomposable.

In map language define \(\Phi\colon M_d\to M_n\) by
\(\Phi(E_{ij})=W_{ij}\), the \(n\times n\) blocks of \(W\).
Apply \(\id_r\otimes\Phi\) to the projector onto
\(\sum_h e_h\otimes x_h\) and test on \(\sum_h e_h\otimes y_h\).
The result is the quadratic form of \(W\) at
\(\sum_h\overline{x_h}\otimes y_h\). For \(r=d-1\) this is nonnegative,
so \(\Phi\) is \((d-1)\)-positive. A sum of a completely positive map
and a completely positive map following transposition would have Choi
matrix \(P+Q^\Gamma\) as above. Indeed the Choi matrix of a completely
positive map is positive by applying its amplification to the
unnormalized maximally entangled projector. Thus \(\Phi\) is indecomposable.

At larger \(n\), include the second factor by a coordinate isometry,
extend \(R\) by zero and \(W\) by the identity on the added coordinates.
Restricting columns cannot increase rank. The extended witness is therefore
still strictly block-positive at the required level, with unchanged pairing.
The partial transpose of the extension still has Schmidt number at
most two. To get strict positivity on both sides in any of these
dimensions, replace \(R\) by \(R+tI\) before normalization, where
\[
               t=\frac{-\Tr(WR)}{2(1+|\Tr W|)}>0 .
\]
This rational perturbation preserves the negative pairing, and the
identity is separable. This proves all the existence assertions from
\eqref{eq:goal} at the indicated sizes.

Section~\ref{sec:sharing} gives the common construction.
Sections~\ref{sec:box} and~\ref{sec:cyclic} prove Theorem~\ref{thm:all}
by induction on the dimension of a box. Sections~\ref{sec:finite}
and~\ref{sec:local} give smaller examples using shifted simplices.
The degree obstruction in Proposition~\ref{prop:degree} concerns a local
test. Section~\ref{sec:minimum} treats the states themselves and proves
the three-row minimum. Sections~\ref{sec:verification} and~\ref{sec:pairs}
describe the finite checks and classify the attainable pairs.

\section{Sharing variables across groups of columns}\label{sec:sharing}

Consider a boundary value read at the group--row pairs
\((c,i)=(0,2),(1,1),(2,0)\), all at time \(2\). For the first and last
occurrences, interchanging the row indices changes the exponent of \(T\)
from \(0\) to \(4\). The factor \(T^{-4}\) left after rescaling controls
both the partial transpose and the contribution of this value to a
row relation.

\subsection{Sites, labels and the state}

Number rows \(0,\ldots,d-1\) and groups \(0,\ldots,C-1\).
Fix a finite nonempty set \(\Pset\subset\Z^d\), with one column
\((c,\beta)\) for each group and \(\beta\in\Pset\), so \(n=C|\Pset|\).
Choose a permutation \(\sigma_c\) for each group. In row \(i\) of column
\((c,\beta)\) read the local site \(s=\beta-e_{\sigma_c(i)}\), where
\(e_0,\ldots,e_{d-1}\) are the standard basis vectors.
Within a group sites correspond one-to-one to labels, so multiple
readings of a site give the same label. Private sites have labels unique
to their group. Each boundary site is read in a single position in its
group. Boundary sites may share a label across groups under two rules.
The integer \(m_\lambda=\norm{s}^2\) must be constant on all occurrences
of label \(\lambda\), and occurrences in different groups \(c,b\) and
physical rows \(i,j\) must satisfy
\begin{equation}\label{eq:time}
                    c+i=b+j .
\end{equation}
In particular \(i\ne j\). Both families below specify every identification.

Let \(\Lset\) be the set of distinct labels. For \(h\in\C^{\Lset}\)
and real \(T,q>1\) define
\begin{equation}\label{eq:state}
 (Vh)_{i,(c,\beta)}=T^{ci}h_\lambda,\qquad
 R=V\diag(q^{2m_\lambda})V^* .
\end{equation}
We identify \(Vh\) with a matrix or its vectorization as appropriate.
The columns \(v_\lambda\) of \(V\) have disjoint nonempty supports. Thus
\(V^*V=\diag(g_\lambda)\), where
\(g_\lambda=\norm{v_\lambda}^2=\sum_{(i,c,\beta)\text{ reading }\lambda}T^{2ci}\).
In particular \(R\succeq0\), \(\rank R=|\Lset|\) and
\(\Tr R=\sum_\lambda q^{2m_\lambda}g_\lambda>0\).

\subsection{A separable operator and a small perturbation}

We use the following observation twice. If a random vector \(p\)
has second moment \(A=\mathbb E\,pp^*\), and a Hermitian form \(H\)
is nonnegative on the span of any two realizations of \(p\), then
\begin{equation}\label{eq:frame}
       \|A^{1/2}HA^{1/2}\|_F\le\Tr(HA).
\end{equation}
Indeed for independent copies \(p,p'\) average the inequality
\(|p^*Hp'|^2\le(p^*Hp)(p'^*Hp')\).
The same proof works for a finite measure of arbitrary mass.

\begin{lemma}\label{lem:ball}
Let \(A\succ0\) be separable and \(E\) Hermitian. If
\(\|A^{-1/2}EA^{-1/2}\|_F<1\), then \(A+E\succ0\) and
\(\SN(A+E)\le2\).
\end{lemma}
\begin{proof}
The norm bound implies positive definiteness by congruence.
Take a Hermitian form \(H\) nonnegative on vectors of Schmidt rank
at most two. In a product decomposition of \(A\) any two vectors
span only such vectors. Hence~\eqref{eq:frame} and Cauchy--Schwarz give
\[
 |\Tr(HE)|\le \|A^{1/2}HA^{1/2}\|_F
                \|A^{-1/2}EA^{-1/2}\|_F\le \Tr(HA).
\]
This suffices by separation. Indeed the trace-one section of the
cone of Schmidt number at most two is the convex hull of a compact
set of rank-one projectors. It is compact, so the cone is closed.
The same argument applies to the separable cone.
\end{proof}

\begin{remark}
This also clarifies the comparison with~\cite{JL}. The normalized
symmetric projection used in their Lemma~4 is separable. Indeed it is
the uniform average of the projectors onto \(v^{\otimes(d+n-2)}\)
for unit \(v\in\C^2\), split after \(d-1\) factors. In the normalized
symmetric basis the phases remove off-diagonal entries and the diagonal
entries are \(\binom mj\int_0^1 t^j(1-t)^{m-j}\,dt=1/(m+1)\),
where \(m=d+n-2\).
Write \(P\) for this normalized projection. As in their lemma,
\(P^\Gamma\succ0\). Indeed, at \(v\) proportional to \((1,z)\) the
partially conjugated vectors have coordinates proportional, up to
fixed nonzero factors, to the linearly independent monomials
\(\bar z^i z^j\), \(0\le i<d,\ 0\le j<n\). They span the whole space.
Thus Lemma~\ref{lem:ball} gives Schmidt number at most two for
\((P+\eps ww^*)^\Gamma\) for all sufficiently small \(\eps>0\),
where \(w\) is the perturbing vector of~\cite[Theorem~7]{JL}.
For every \(\eps>0\) the range of \(P+\eps ww^*\) is
\(\operatorname{ran}P+\C w\), so their range argument still gives
\eqref{eq:jl}. The missing step for the pair \((d,2)\) is reaching
\(d\) on the original side.
\end{remark}

For \(s\in\Z^d\) write \(z^s=\prod_i z_i^{s_i}\).
Let \(z_i=\exp(g_i+\mathrm i\theta_i)\) with independent centered
real Gaussians \(g_i\) of variance \(\log q\) and independent uniform
phases \(\theta_i\), independent also of the \(g_i\). Then
\begin{equation}\label{eq:moment}
   \mathbb E\,z^s\overline{z^{s'}}=
            \one_{s=s'}q^{2\norm{s}^2}.
\end{equation}
The phases separate distinct integer sites. On the diagonal the
Gaussian moment formula gives \(\exp(2\norm s^2\log q)\).

\begin{lemma}\label{lem:ppt}
If \(m=\max_\lambda m_\lambda\), \(q^{2m}<2\) and
\(2dn/T<1-q^{-4}\), then \(R^\Gamma\succ0\) and \(\SN(R^\Gamma)\le2\).
\end{lemma}
\begin{proof}
Write \(R^\Gamma=A+E\), retaining just the within-group blocks in
\(A\). Before transposition the block of group \(c\) is the second
moment of the product vector with entries
\[
                 (T^{ci}z_{\sigma_c(i)}^{-1})\,z^\beta .
\]
Indeed within that group two sites agree exactly when their labels
agree, so~\eqref{eq:moment} gives~\eqref{eq:state}.
The expectation belongs to the closed separable cone. Conjugating the
first factor of each product vector gives the corresponding block of
\(A\), so \(A\) is separable.

Let \(D\) be diagonal with entry \(T^{-ci}q^{-m_\lambda}\) at
\((i,c,\beta)\) using its original label. We estimate \(DAD\) and \(DED\).
Within a group, an entry between \((i,\beta)\) and \((j,\beta')\)
survives precisely when the swapped sites are equal. Equivalently,
\(\gamma=\beta+e_{\sigma_c(i)}=\beta'+e_{\sigma_c(j)}\).
Writing \(u=e_{\sigma_c(i)}\) and \(v=e_{\sigma_c(j)}\), we have for \(i\ne j\)
\[
 2\norm{\gamma-u-v}^2-\norm{\gamma-2u}^2-\norm{\gamma-2v}^2=-4 .
\]
The block for each \(\gamma\) is therefore
\((1-q^{-4})I+q^{-4}\one\one^*\), with \(\one\) the vector of ones.

Between groups, partial transposition sends a pair reading the same
label at \((c,i)\) and \((b,j)\) to \((c,j)\) and \((b,i)\), in group--row
notation. The exponent of \(T\) after congruence is
\begin{equation}\label{eq:exp}
            ci+bj-cj-bi=(c-b)(i-j)=-(i-j)^2\le-1
\end{equation}
by~\eqref{eq:time}. In particular \((0,2)\) and \((2,0)\) give \(T^{-4}\).
The remaining factor is at most \(q^{2m}<2\). With at most \((dn)^2\)
entries we obtain
\[
        \|DED\|_F\le 2dn/T<1-q^{-4}\le\lambda_{\min}(DAD).
\]
In particular \(A\succ0\). The matrix \(U=(DAD)^{-1/2}DA^{1/2}\)
is unitary, and
\[
 U(A^{-1/2}EA^{-1/2})U^*=(DAD)^{-1/2}DED(DAD)^{-1/2}.
\]
The Frobenius norm of the right side is at most
\(\|DED\|_F/\lambda_{\min}(DAD)<1\). Lemma~\ref{lem:ball} applies to
the original \(A,E\). The diagonal scaling need not be a local filter.
\end{proof}

\subsection{One relation for the entire matrix}

Choose real weights \(w_\lambda\), nonnegative on boundary labels, and
\(\eps,B>0\). Define
\begin{equation}\label{eq:witness}
 V^+=(V^*V)^{-1}V^*,\qquad
 W=(V^+)^*\diag(w_\lambda+\eps)V^+ +B(I-VV^+).
\end{equation}
The identity \(V^+V=I\) gives
\begin{equation}\label{eq:pair}
                  \Tr(WR)=\sum_\lambda(w_\lambda+\eps)q^{2m_\lambda}.
\end{equation}
We no longer need the scaling and perturbation of Lemma~\ref{lem:ppt}.
For \(\ket X\) write \(h=V^+\ket X\) for its label coordinates and
\(D=\ket X-Vh\) for the orthogonal residual. Put \(U=\norm h\) and
\(E=\norm D\). Since \(VV^+\) is an orthogonal projection,
\begin{equation}\label{eq:form}
 \bra XW\ket X=\sum_\lambda w_\lambda|h_\lambda|^2+\eps U^2+BE^2 .
\end{equation}
The last term will control vectors outside the range of \(V\).

\begin{lemma}\label{lem:relation}
Suppose \(\rank X<d\), \(0<\eta<1\) and \(T\eta^2>1\).
In each group \(c\) there are coefficients \(a^{(c)}\) of maximum modulus
one and a local array \(f^{(c)}\) on its sites such that
\begin{align}
 \sum_c\norm{f^{(c)}}^2&\le U^2,\qquad
 \sum_{c,s}w^{(c)}_s |f^{(c)}_s|^2\le\sum_\lambda w_\lambda|h_\lambda|^2 ,
 \label{eq:count}\\
 \left|\sum_{j=0}^{d-1}a^{(c)}_j f^{(c)}_{\beta-e_j}\right|
     &\le d(E+\eta U)\qquad(\beta\in\Pset). \label{eq:res}
\end{align}
Here \(w_s^{(c)}\) is the weight of the label at site \(s\) in group \(c\).
\end{lemma}
\begin{proof}
Choose \(\xi\) with \(\max_i|\xi_i|=1\) and
\(\sum_i\xi_i X_{i,(c,\beta)}=0\) in every column.
Write \(M_c=\max_i|\xi_i|T^{ci}\ge1\).
Set \(a^{(c)}_{\sigma_c(i)}=\xi_iT^{ci}/M_c\), replacing coefficients of
modulus less than \(\eta\) by zero. If two occurrences of a shared label
both retain their coefficients, then
\[
 |\xi_i|T^{ci}\ge\eta|\xi_j|T^{cj},\qquad
 |\xi_j|T^{bj}\ge\eta|\xi_i|T^{bi}.
\]
Both \(\xi_i,\xi_j\) are nonzero. Multiplication and~\eqref{eq:exp}
give \(\eta^2\le T^{-(i-j)^2}\le T^{-1}\), a contradiction. For instance,
retaining both \((0,2)\) and \((2,0)\) would require \(\eta^2\le T^{-4}\).

Copy \(h_\lambda\) to each private site and to each boundary site on a
retained row. Set the remaining boundary entries to zero. This retains
every private coordinate once and each boundary coordinate at most once,
proving~\eqref{eq:count} even for signed private weights.
Before truncation the local residual is
\(-\sum_i\xi_i D_{i,(c,\beta)}/M_c\), of modulus at most \(dE\).
Each omitted term costs at most \(\eta U\). A boundary site occurs only
once locally, so setting its value to zero on a deleted row changes
no retained term. This proves~\eqref{eq:res}.
\end{proof}

\section{A weighted recurrence on a finite box}\label{sec:box}

We seek interior mass close to one at a cost of at most slightly more
than one on \emph{each} incoming face. The cyclic choice of rows in
Section~\ref{sec:cyclic} reduces \(C(d-1)\) local faces to \(C-1\) distinct
faces. The errors must not exhaust the saving of one unit over \(C\) groups.

Fix the final dimension \(d\) and set \(H_0=10^5d^3\).
In \(p\) coordinates take a box
\(Q=\prod_{i=1}^p\{0,\ldots,m_i-1\}\).
The incoming face \(F_i\) has coordinate \(i\) fixed at \(-1\), with
all other coordinates in their original ranges. Write \(b_i\) for
the coordinate steps of \(\Z^p\). Combine data \(y\) on \(Q\) and
\(z_i\) on \(F_i\) into one array \(f\). Given \(a\in\C^{p+1}\), let
\[
 r_a(s)=a_0y(s)+\sum_{i=1}^p a_i f(s-b_i)\qquad(s\in Q).
\]
For a real weight \(u\) write \(u[x]=\sum_s u(s)|x(s)|^2\) and
\(u^\pm(s)=\max\{\pm u(s),0\}\). All unweighted array norms are Euclidean.

\begin{lemma}[Box estimate]\label{lem:box}
After \(p-1\) updates of~\eqref{eq:rec}, \(1\le p\le d-1\), there exist
a box \(Q\) of size \(N\), rational weights \(u\) on \(Q\) and nonnegative
rational weights \(v_i\) on \(F_i\), with
\begin{equation}\label{eq:mass}
 \sum_{s\in Q}u^+(s)\le1,\qquad
 \sum_{s\in Q}u(s)\ge1-\frac{3p}{H_0},\qquad
 \sum_{s\in F_i}v_i(s)\le1+\frac{3p}{H_0}
 \quad\text{for each }1\le i\le p .
\end{equation}
For every array \(f\) and every nonzero \(a\in\C^{p+1}\),
\begin{equation}\label{eq:box}
           u[y]\le\sum_{i=1}^p v_i[z_i]+
                 K\,\frac{\norm{r_a}^2}{\norm a_\infty^2}.
\end{equation}
\end{lemma}

\noindent
The separate face bounds in~\eqref{eq:mass} are essential. For a fixed
\(i\), take \(a_0=1\), \(a_i=-1\) and the other coefficients zero.
Constant data one on \(Q\) and \(F_i\), with zero data on the other faces,
give \(r_a=0\). Thus \(\sum_{F_i}v_i\ge\sum_Q u\) for every \(i\).

\subsection{The induction and the choice of weights}

\begin{proof}[Proof of Lemma~\ref{lem:box}]
Start with \(p=1\), \(m=H_0\) sites and data
\(Z=y_{-1},y_0,\ldots,y_{m-1}\).
Take \(u(0)=1\), \(u(m-1)=-2/m\), all other interior weights zero,
and \(v_1(-1)=1+1/m\). This gives~\eqref{eq:mass}.
Normalize \(\norm a_\infty=1\) and put \(R=\norm{r_a}\).
If \(|a_0|=1\), the first equation gives \(|y_0|\le|Z|+R\).
Otherwise \(|a_1|=1\). Write \(s=|a_0|\). The first equation and
backward iteration of the others give
\[
 s|y_0|\le |Z|+R,\qquad
 |y_0|\le s^{m-1}|y_{m-1}|+\sqrt m\,R .
\]
Thus \(b=\max\{0,|y_0|-\sqrt m\,R\}\) satisfies
\(sb\le |Z|+R\) and \(b\le s^{m-1}|y_{m-1}|\).
For \(s>0\) raise the first bound to the power \(m-1\), multiply by the second
and cancel \(s^{m-1}\). The arithmetic--geometric mean inequality
gives \(b\le(1-1/m)(|Z|+R)+|y_{m-1}|/m\), also true when \(s=0\).
For \(|a_0|<1\) we therefore have
\[
 |y_0|\le (1-1/m)|Z|+|y_{m-1}|/m+2\sqrt m\,R .
\]
In either case square the data and error terms with factors
\(1+1/m\) and \(1+m\) respectively, using convexity on the data.
This gives~\eqref{eq:box} with \(K=4m(m+1)\).

At the step from \(p-1\) to \(p\), let \(Q,N,u,v_i,K\) denote the old
objects. Append \(0\le t<M\) to \(Q\), with \(H,J,L_*,M,K'\) given
by~\eqref{eq:rec}. We have \(N,K,d\le H\) and \(H\ge H_0\).
Normalize \(\norm a_\infty=1\), write the new face as \(Z=z_p=y_{-1}\),
and denote the other slices by \(y_t,z_{i,t}\). We write \(R_t\) for the
slice of the residual \(r_a\) at time \(t\):
\[
 R_t=a_0 y_t+a_p y_{t-1}+G_t,\qquad
 G_t(s)=\sum_{i=1}^{p-1}a_i f(s-b_i,t) .
\]
Set \(b=\max_{1\le i<p}|a_i|\) and put
\(A_t^2=\norm{y_t}^2+\sum_{i<p}\norm{z_{i,t}}^2\).
For each \(i<p\) the transverse shift reads a subset of these data
without repetition, so \(\norm{G_t}\le db A_t\).

A Fourier transform in \(t\) combines \(a_0\) and \(a_p\) into one
coefficient, which can nearly vanish at some frequency. We average
over damping lengths so that the same weights work for every \(a\).

Write \(\Av_L\) for the arithmetic mean over the \(J\) lengths
\(L=4H^{21j}\), \(0\le j<J\). At one length set
\[
 r=1-L^{-1},\qquad w_t=(1-r^2)r^{2t},\qquad
 g_t=H^{-10}\bigl(L^{-1}\one_{t<HL}+\one_{t=M-1}\bigr)
                  +w_t\one_{t\ge HL}.
\]
For each \(0\le t<M\) use the rational weights
\begin{equation}\label{eq:weights}
 \begin{aligned}
 u'(s,t)&=\Av_L\bigl(w_tu(s)-g_t\bigr) &&(s\in Q),\\
 v_i'(s,t)&=\Av_L\bigl(w_t v_i(s)+g_t\bigr) &&(s\in F_i,\ i<p),\\
 v_p'(s)&=(1+2H^{-2})u^+(s)+2H^{-5} &&(s\in Q).
 \end{aligned}
\end{equation}
We have \(HL<M\) and \(r^L\le1/2\), the latter by expanding
\((1+1/(L-1))^L\). Thus
\begin{equation}\label{eq:tail}
 \sum_{t=0}^{M-1}g_t\le H^{-9}+H^{-10}+4^{-H}\le H^{-8},
 \qquad r^{2M}\le4^{-H^2L_*}\le(HL_*)^{-100}.
\end{equation}
For the last inequality raise \(4^{HL_*}\ge HL_*\) to the power
\(H\ge100\). We also used \(4^H\ge H^{10}\) for integers \(H\ge100\),
which follows by induction.

Since \(\sum_{0\le t<M}w_t=1-r^{2M}\), the sum of the positive parts
of \(u'\) is at most \(\sum_Q u^+\le1\). The loss of signed box
mass at each length is at most \(r^{2M}+NH^{-8}\).
Each old face gains at most \(NH^{-8}\), and the new face has mass at most
\(1+2H^{-2}+2NH^{-5}\). Each loss or excess is less than \(3/H_0\).
This proves~\eqref{eq:mass} at the new step.

\subsection{The estimate at a single length}

Define
\[
 D_0=\max\{b,\big||a_0|-|a_p|\big|\},\qquad
 D_r=\max\{b,\big||a_0|-r|a_p|\big|\}.
\]
Then \(|D_r-D_0|\le1/L\). Call a length exceptional if
\(H^{-10}<LD_0<H^{10}\). For fixed \(a\) there is at most one such
length, since consecutive lengths have ratio \(H^{21}\).
Near cancellation before damping costs only the usual face weight;
near cancellation caused by damping incurs one exceptional charge.
Otherwise a uniform gap in frequency permits backward continuation.
With finite time sums taken over \(0\le t<M\), our aim is
\begin{equation}\label{eq:scale}
 \sum_t w_t u[y_t]\le
 \sum_t\left(w_t\sum_{i<p}v_i[z_{i,t}]+g_t A_t^2\right)
       +K'\sum_t\norm{R_t}^2+\mathcal B_L(Z),
\end{equation}
where we may take
\begin{equation}\label{eq:initial}
 \mathcal B_L(Z)=(1+2H^{-2})u^+[Z]+
       \bigl(H^{-5}+\one_{\{L\text{ exceptional}\}} H^{14}\bigr)\norm Z^2 .
\end{equation}
The same \(Z\) and \(a\) are used at every length. Thus the exceptional
term costs at most \(H^{14}/J=H^{-6}\) times \(\norm Z^2\) on average.
Since \(H^{-5}+H^{-6}\le2H^{-5}\), moving \(g_t\norm{y_t}^2\)
to the left and keeping the other parts of \(g_t A_t^2\) on the right
gives precisely~\eqref{eq:box} with the weights~\eqref{eq:weights}.
It remains to prove~\eqref{eq:scale}.

\subsection{Near cancellation}

If \(LD_0\le H^{-10}\), take \(s_0=1\). Otherwise, if
\(LD_r\le H^{-10}\), take \(s_0=r\). In the latter case
\(H^{-10}<LD_0\le1+H^{-10}\), so \(L\) is exceptional.
In either case \(b\le H^{-10}/L\) and
\(\big||a_0|-s_0|a_p|\big|\le H^{-10}/L\).
One of \(|a_0|,|a_p|\) equals one. Since \(s_0\ge3/4\), it follows
that \(|a_0|\ge1/2\).

For the first \(m=HL\) slices put \(Y_t=s_0^t y_t\), \(Y_{-1}=Z/s_0\)
and \(\lambda=-s_0 a_p/a_0\). The recursion becomes
\[
 Y_t=\lambda Y_{t-1}+s_0^t(R_t-G_t)/a_0 .
\]
For \(0\le j\le m\) we have
\[
 |\lambda|^j\le(1+2H^{-10}/L)^{HL}\le(1-2H^{-9})^{-1}\le1+4H^{-9}.
\]
The middle estimate bounds the binomial expansion by a geometric sum.
In particular \(|\lambda|^j/|a_0|\le4\).
Iterating the recursion and applying Cauchy--Schwarz to at most \(m\)
terms gives, for \(0\le t<m\),
\begin{equation}\label{eq:near}
 \norm{Y_t-\lambda^{t+1}Z/s_0}^2
  \le32m\left(\sum_{j=0}^{m-1}\norm{R_j}^2+
      d^2H^{-20}L^{-2}\sum_{j=0}^{m-1} A_j^2\right).
\end{equation}
Indeed \(\norm{R_j-G_j}^2\le2\norm{R_j}^2+2d^2 b^2 A_j^2\).

Use \(u[y_t]\le s_0^{-2t}u^+[Y_t]\).
Split \(Y_t\) into its initial term and the error in~\eqref{eq:near}
using the squared seminorm \(u^+[\cdot]\), with factors
\(1+H^{-2}\) and \(1+H^2\), respectively. The sum
\(\sum_{t<m}w_t s_0^{-2t}\) is at most one for \(s_0=1\) and equals
\(m(1-r^2)\le2H\) for \(s_0=r\). In the first case the initial term
costs at most
\[
 (1+H^{-2})(1+4H^{-9})^2u^+[Z]\le(1+2H^{-2})u^+[Z].
\]
In the second case \(r^{-2}\le16/9\) and \(u^+[Z]\le\norm Z^2\), so
\(8H\norm Z^2\) suffices. The exceptional term in~\eqref{eq:initial}
covers this cost.

For the error, the coefficient of the residual sum is at most
\(32m(1+H^2)2H\le128H^4L\le K'\).
The coefficient of \(\sum_{j<m}A_j^2\) is consequently at most
\(128d^2H^{-16}/L\le H^{-10}/L\), covered by \(g_j\).
For \(t\ge m\) one has \(w_t u[y_t]\le w_t A_t^2\le g_t A_t^2\).
This proves~\eqref{eq:scale} in both cases.

\subsection{The Fourier estimate and the two endpoints}

It remains to treat \(LD_0>H^{-10}\) and \(LD_r>H^{-10}\).
Write \(D=D_r\in(0,1]\). In the Fourier estimate below the old residual
term has coefficient \(K/D^2\). Extending the data by zero to the left
would introduce a term of size \(|a_p|\norm Z\) at time zero.
Instead we continue the damped data backwards so that the residual
energy of the continuation is of order \(D\norm Z^2\).

For \(0\le t<M\) put \(Y_t=r^t y_t\) and \(Z_{i,t}=r^t z_{i,t}\)
for \(i<p\). Set the transverse boundary data \(Z_{i,t}\) to zero
outside this interval, and \(Y_t=0\) for \(t\ge M\).
Choose a unit scalar \(\theta\) such that
\(\abs{a_0+ra_p\theta}=\big||a_0|-r|a_p|\big|\), and put
\[
                 Y_{-j}=r^{-1}\big((1-D)\theta\big)^{j-1}Z
                    \qquad(j\ge1).
\]
When \(D=1\) only \(Y_{-1}=Z/r\) is retained.
Let \(S_t\) be the residual on \(\Z\) for the extended arrays with
coefficients \(a_0,\ldots,a_{p-1},ra_p\). At time zero
\(ra_pY_{-1}=a_pZ\). Consequently
\[
 S_t=r^tR_t\quad(0\le t<M),\qquad
 S_M=r^M a_p y_{M-1},\qquad S_t=0\quad(t>M).
\]
For \(t<0\) the longitudinal coefficient is
\(a_0+ra_p(1-D)\theta\), of modulus at most \(2D\).
The transverse shifts contribute at most \((p-1)D\norm{Y_t}\) since
\(b\le D\). The geometric series gives
\begin{equation}\label{eq:backward}
 \sum_{t<0}\norm{Y_t}^2
   =\frac{r^{-2}\norm Z^2}{D(2-D)}\le\frac{2}{D}\norm Z^2,
 \qquad
 \sum_{t<0}\norm{S_t}^2\le2(d+2)^2 D\norm Z^2 .
\end{equation}

Take Fourier series \(\widehat Y(\omega)=\sum_{t\in\Z}Y_t e^{it\omega}\).
All series are absolutely summable. In the old box the transformed
residual has coefficient vector
\((a_0+ra_p e^{i\omega},a_1,\ldots,a_{p-1})\), whose maximum modulus is
at least \(D\) at every frequency. We can therefore apply the induction
hypothesis~\eqref{eq:box} pointwise, integrate against
\(d\omega/(2\pi)\) and use Parseval coordinate by coordinate. This is
valid for the signed sum on the left as well. We obtain
\[
 \sum_{t\in\Z} u[Y_t]\le
 \sum_{t=0}^{M-1} r^{2t}\sum_{i<p}v_i[z_{i,t}]
                  +KD^{-2}\sum_{t\in\Z}\norm{S_t}^2 .
\]
Multiply by \(1-r^2\le2/L\). Since \(LD>H^{-10}\), the coefficient
on \(\sum_{t=0}^{M-1}\norm{R_t}^2\) is at most \(2KH^{20}L\le K'\).
The term at \(M\) costs at most
\(2KH^{20}Lr^{2M}\norm{y_{M-1}}^2\). By~\eqref{eq:tail} its coefficient
is at most \(H^{-10}\), covered by \(g_{M-1}\).

By~\eqref{eq:mass} on the old box, \(\sum u^-\le3(p-1)/H_0<1\).
Moving the negative times to the right thus costs at most
\((1-r^2)\sum_{t<0}\norm{Y_t}^2\) in addition to their residuals.
By~\eqref{eq:backward} the two contributions together are at most
\[
 \frac{4(1+K(d+2)^2)}{LD}\norm Z^2
                  \le\frac{H^4}{LD}\norm Z^2.
\]
At an exceptional length this is at most \(H^{14}\norm Z^2\).
Otherwise \(LD_0\ge H^{10}\), hence \(LD\ge H^{10}-1\), and
\(H^4/(LD)\le2H^{-6}\le H^{-5}\).
This establishes~\eqref{eq:scale} with~\eqref{eq:initial} in the last
case. Averaging completes the induction.
\end{proof}

\section{Cyclic identification of the incoming faces}\label{sec:cyclic}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Use the terminal box \(Q\) of Lemma~\ref{lem:box} with \(p=d-1\),
size \(N\) and weights \(u,v_j\). Take \(C=(d-1)^2+1\), \(n=CN\) and
\begin{equation}\label{eq:embed}
 \sigma_c(i)=(c+i)\bmod d,\qquad
 \ell(s)=\left(-\sum_{j=1}^p s_j,s_1,\ldots,s_p\right),\qquad
 \Pset=\{e_0+\ell(s):s\in Q\}.
\end{equation}
The map \(\ell\) is injective and \(\ell(b_j)=e_j-e_0\).
Thus in the column for \(s\), local row \(0\) reads \(\ell(s)\) and
local row \(j>0\) reads \(\ell(s-b_j)\).
In group \(c\), give \(\ell(s)\) for \(s\in Q\) the private label
\((y,c,s)\) of weight \(-u(s)\). For \(s\in F_j\) give \(\ell(s)\)
the label \((z,c+i,s)\) of weight \(v_j(s)\), where \(i\) is the unique
physical row with \(\sigma_c(i)=j\). This site is read only in the
column for \(s+b_j\) in that row.

A time \(t=c+i\) with residue \(j\ne0\) modulo \(d\) therefore carries
the entire face \(F_j\). Times divisible by \(d\) carry no boundary
labels. Shared labels have the same site and satisfy~\eqref{eq:time}.
For \(d=3\), the pairs \((0,2),(1,1),(2,0)\) read the same site
\(\ell(s)\) for each \(s\in F_2\) at time \(2\). In general, adjacent groups
have \(d-1\) consecutive times in common and hence share at least one face.
The corresponding off-diagonal blocks of \(R\) are nonzero.

The times run from \(0\) to \(C+d-2=d(d-1)\). Each nonzero
residue occurs \(d-1\) times, so exactly \(C-1\) times carry faces.
This is the shortest chain with fewer boundary times than groups,
even allowing arbitrary row permutations in~\eqref{eq:embed}.
Indeed, for \(C\) groups there are \(C+d-1\) times, so at least
\(d\) of them must carry no face. Any two times less than \(d\)
apart lie in a common group window, which has just one row without
an incoming face. The unused times must therefore span at least
\(d(d-1)\) steps, forcing \(C+d-2\ge d(d-1)\).
Put \(\delta=3(d-1)/H_0\). Counting each distinct label once gives
\begin{equation}\label{eq:negative}
 \sum_\lambda w_\lambda
 \le -C(1-\delta)+(C-1)(1+\delta)
 \le -1+2d^2\delta\le -1+6/10^5.
\end{equation}
Also \(\sum_Q|u|\le1+\delta\), and each face has at most \(N\) sites.
The same count yields \(\sum_\lambda|w_\lambda|\le4C\) and
\(|\Lset|\le3CN\).

With \(m=\max_\lambda m_\lambda\) and \(P=Knd^2\), choose
\begin{equation}\label{eq:generalparams}
 \begin{aligned}
 q&=1+\frac1{10^4d^2(1+m)}, & \eps&=\frac1{100n},
 &\eta&=\frac{\eps}{100P},\\
 T&=2+\left\lceil\eta^{-2}+\frac{2dn}{1-q^{-4}}\right\rceil,
 & B&=4P .
 \end{aligned}
\end{equation}
The binomial expansion gives
\(q^{2m}\le(1-2m(q-1))^{-1}\le1+1/(1000d^2)\).
Thus Lemmas~\ref{lem:ppt} and~\ref{lem:relation} apply. By
\eqref{eq:pair} and~\eqref{eq:negative},
\[
 \Tr(WR)
 \le -1+6/10^5+\frac{4C}{1000d^2}+6n\eps<0 .
\]

For \(\rank X<d\), use the local arrays of Lemma~\ref{lem:relation}.
Under~\eqref{eq:embed}, the expression in~\eqref{eq:res} is exactly
the box residual at \(s\) with the retained coefficients, whose maximum
modulus is one. Applying~\eqref{eq:box} in each group, summing over
the \(n\) columns and using~\eqref{eq:count} gives
\[
 \sum_\lambda w_\lambda|h_\lambda|^2\ge -Knd^2(E+\eta U)^2 .
\]
Inserting this into~\eqref{eq:form} gives
\[
 \bra XW\ket X\ge(\eps-2P\eta^2)U^2+(B-2P)E^2 .
\]
Both coefficients are positive by~\eqref{eq:generalparams}, and
\(U=E=0\) forces \(X=0\). All weights and matrix entries are rational.
This proves~\eqref{eq:goal} and hence the theorem.
\end{proof}

This induction uses no lower-dimensional PPT state. The large cost in
dimension comes from separating the damping lengths in the box estimate.

\section{Finite examples from shifted simplices}\label{sec:finite}

For \(d=3,4\), we can use much smaller sets of columns by proving the
local inequality directly. We first specify the states and witnesses.
Section~\ref{sec:local} proves block positivity for the entire continuum
of complex row relations.

\subsection{The family and its parameters}

Let \(\Pset_d(k)\) be the weak compositions of \(k\) into \(d\) parts,
ordered lexicographically from largest to smallest. Take integers
\(k,C\ge1\), \(\Pset=\Pset_d(k)\), and \(\sigma_c=\id\) in each of the
\(C\) groups. A site \(s=\beta-e_i\) has one of two labels.
\begin{itemize}
\item If \(\beta_i>0\), use the private label \((y,c,s)\).
Every \(s\in\Pset_d(k-1)\) is read in the column \(\beta=s+e_i\)
of each row \(i\) in that group.
\item If \(\beta_i=0\), delete coordinate \(i\) of \(\beta\), keeping the
other coordinates in order, to get
\(b\in\Pset_{d-1}(k)\), and use the boundary label \((z,c+i,b)\).
To reconstruct an occurrence of \((z,t,b)\) in row \(i\), take
\(c=t-i\) if \(0\le t-i<C\) and insert a zero in \(b\) at position \(i\).
\end{itemize}
In the second case \(m_\lambda=1+\norm b^2\) is independent of the
occurrence. In particular~\eqref{eq:time} holds. Counting columns and
labels gives
\begin{equation}\label{eq:sizes}
 n=C\binom{k+d-1}{d-1},\qquad
 \rank R=C\binom{k+d-2}{d-1}+(C+d-1)\binom{k+d-2}{d-2}.
\end{equation}
For \(d=3\) and \(k=2\) the six columns are
\(200,110,101,020,011,002\), written as strings of their parts.
At time \(2\) the pairs \((0,2),(1,1),(2,0)\) read columns \(200,200,020\),
respectively, for \(b=(2,0)\). Unlike the box construction, here it is
the tuple left after deletion, not the site, that agrees at a common
time for a shared label.

For the rational examples use \(T=10^{32}\), \(q=1+10^{-6}\),
\(\eps=1/100\), \(B=10^{24}\) and
\[
\begin{array}{c@{\qquad}c@{\qquad}r@{\qquad}r@{\qquad}c}
\toprule
 d & k & C & n & \eta\\
\midrule
 3&2&11&66&2\cdot10^{-10}\\
 4&5&39&2184&10^{-15}\\
 4&4&277&9695&10^{-15}\\
 4&4&300&10\,500&10^{-15}\\
\bottomrule
\end{array}
\]
We have \(m_\lambda\le k^2+1\le26\), \(dn\le42\,000\),
\(q^{52}<2\), \(1-q^{-4}>3\cdot10^{-6}\) and \(T\eta^2>1\).
Thus Lemmas~\ref{lem:ppt} and~\ref{lem:relation} apply.
For \(d=3\) the same lemmas apply throughout~\eqref{eq:family} with
\(k=2,C=11\), since \(1.000199^{164}<2\) and \(T\eta^2\ge4\).

\subsection{Integer weights and exact pairings}

For \(d=3\) let the private weights be the entries of \(Y\), indexed
by \(c=0,\ldots,10\) and \(s\in\Pset_3(1)\). Use \(Z\) for the boundary
weights, indexed by \(t=0,\ldots,12\) and \(b\in\Pset_2(2)\).
The column orders are \(100,010,001\) and \(20,11,02\), respectively.
\begingroup
\small
\setlength{\arraycolsep}{4.5pt}
\[
Y=\begin{pmatrix}
-2338&-2554&-2331\\
-4414&-4744&-3809\\
-6279&-6770&-5590\\
-7934&-8546&-7301\\
-8898&-9684&-8559\\
-9180&-9995&-9180\\
-8559&-9684&-8898\\
-7301&-8546&-7934\\
-5590&-6770&-6279\\
-3809&-4744&-4414\\
-2331&-2554&-2338
\end{pmatrix},
\qquad
Z=\begin{pmatrix}
1631&857&1076\\
3862&1793&2279\\
5948&2838&3929\\
8051&4013&6027\\
9645&4997&7956\\
10376&5642&9585\\
10345&5863&10345\\
9585&5642&10376\\
7956&4997&9645\\
6027&4013&8051\\
3929&2838&5948\\
2279&1793&3862\\
1076&857&1631
\end{pmatrix}.
\]
\endgroup
For \(d=4\) use the partition formed by deleting zeros and sorting the
parts of \(s\) or \(b\) in decreasing order. The weights are independent
of the group and time. For \(k=4\) use
\[
\begin{array}{c@{\quad}rrr@{\qquad}rrrr}
\toprule
 &\multicolumn{3}{c}{\text{Private}}&\multicolumn{4}{c}{\text{Boundary}}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-8}
 \text{Partition}&3&21&111&4&31&22&211\\
 \text{Weight}&-995&-493&-335&1500&670&520&345\\
\bottomrule
\end{array}
\]

For \(k=5\) use
\[
\begin{array}{c@{\quad}rrrrr}
\toprule
 \text{Private}&4&31&22&211&1111\\
 \text{Weight}&-6047&-2708&-2142&-1321&-869\\
\midrule
 \text{Boundary}&5&41&32&311&221\\
 \text{Weight}&9835&4036&2841&1761&1334\\
\bottomrule
\end{array}
\]
For \(d=4\) let \(Y_*\) be the sum of the private weights in one
group and \(Z_*\) the sum at one boundary time. The total is
\(C(Y_*+Z_*)+3Z_*\). At degree four \((Y_*+Z_*,Z_*)=(-121,11115)\),
whereas at degree five the pair is \((-6205,80052)\).
Thus each additional group reduces the total weight by \(6205\) rather
than \(121\). This offsets the cost of the three extra boundary times
in just \(39\) groups, despite the increase from \(35\) to \(56\) columns
per group.
The sums of distinct label weights in the order of the parameter
table are \(-294,-1839,-172,-2955\).

For an exact evaluation of~\eqref{eq:pair} put \(x=q^2\) and
\(c_j=\sum_{m_\lambda=j}(100w_\lambda+1)\).
Then \(100\Tr(WR)=\sum_j c_j x^j\).
For \(4\times2184\) the nonzero coefficients are
\[
\begin{array}{r@{\quad}rrr}
 j&4&6&8\\
 c_j&-3389061&-61822332&-50122566\\
\midrule
 j&10&12&14\\
 c_j&-109925406&22188726&71593452\\
\midrule
 j&16&18&26\\
 c_j&-94333044&101707452&123921126
\end{array}
\]
and give \(-1758<\Tr(WR)<-1757\). The other three cases are as follows.
All omitted coefficients vanish.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
 \(j\)&\(3\times66\)&\(4\times9695\)&\(4\times10\,500\)\\
\midrule
 1 & \(-20785667\) & \(0\) & \(0\)\\
 3 & \(4614313\)   & \(-37116892\)  & \(-40198800\)\\
 5 & \(16142026\)  & \(-163869876\) & \(-177476400\)\\
 7 & \(0\) & \(28980840\) & \(31361409\)\\
 9 & \(0\) & \(-66564052\) & \(-72129891\)\\
 11& \(0\) & \(112561680\) & \(121807818\)\\
 17& \(0\) & \(126000840\) & \(136350909\)\\
\midrule
 \(\Tr(WR)\) & \((-292,-291)\)&\((-34,-33)\)&\((-2806,-2805)\)\\
\bottomrule
\end{tabular}
\end{center}
For \(m=k^2+1\), compare \(\sum_j c_j\,1000001^{2j}1000000^{2(m-j)}\)
with each endpoint multiplied by \(100\cdot1000000^{2m}\).
These comparisons use only integers.
For \(3\times66\), division by \(x>0\) shows that the pairing is
negative exactly under the last inequality of~\eqref{eq:family}.

\section{Certifying the finite witnesses}\label{sec:local}

Block positivity requires a test for every complex row relation.
We first impose such a relation exactly within a group. Dividing out
the phases leaves an ordered simplex of squared moduli. A subdivision
of this simplex will allow us to prove positivity with integer matrices.
We then estimate how far an approximate solution of the relation can
lie from its kernel.

\begin{lemma}[Local inequality]\label{lem:local}
Let \(\Jset=\{\beta-e_i:\beta\in\Pset_d(k),\ 0\le i<d\}\) and take
the weights \(w_s\) of any one group in Section~\ref{sec:finite}.
For \(a\in\C^d\setminus\{0\}\) and \(f\in\C^{\Jset}\),
\begin{equation}\label{eq:localeq}
 \sum_i a_i f_{\beta-e_i}=0\quad(\beta\in\Pset_d(k))
 \qquad\Longrightarrow\qquad \sum_{s\in\Jset} w_s |f_s|^2\ge0 .
\end{equation}
\end{lemma}

\subsection{Eliminating the phases and the dependent sites}

\begin{proof}[Proof of Lemma~\ref{lem:local}]
First suppose every \(a_i\ne0\). Permute the coordinates to put the
moduli in decreasing order, permuting the site weights with them, and
normalize the largest modulus to one. Put \(x_i=|a_i|^2\).
Write \(f_s=a^s h_s\), with \(a^s=\prod_i a_i^{s_i}\), allowing the
exponent \(-1\) at a boundary site. Each term in the equation for
\(\beta\) has the same factor \(a^\beta\). Thus
\[
             h_{\beta-e_0}=-\sum_{i=1}^{d-1} h_{\beta-e_i}.
\]
Use the sites \(\beta-e_0\) as dependent coordinates in decreasing
order of \(\beta_0\). A dependent site on the right is indexed by
\(\beta'=\beta-e_i+e_0\), with \(\beta'_0>\beta_0\). It was therefore
computed earlier. All other sites are free. This describes every solution
as \(h=Dv\), where \(v\) lists the free entries in decreasing
lexicographic order. The corresponding rows of \(D\) are the identity.
For \((d,k)=(3,2),(4,4),(4,5)\) the integer matrix \(D\) has size
\(12\times6\), \(80\times45\), \(119\times63\), respectively.

Multiplying the quadratic form by the positive factor \(\prod_i x_i\)
reduces the claim to
\begin{equation}\label{eq:poly}
 G(x)=D^{\mathsf T}\diag\left(w_s\prod_i x_i^{s_i+1}\right)D\succeq0,
 \qquad 1=x_0\ge x_1\ge\cdots\ge x_{d-1}\ge0 .
\end{equation}
All exponents are nonnegative and their sum is \(g=k+d-1\).
The matrix is real symmetric, so positivity over the reals implies
positivity on complex vectors.

We explain separately how the case of zero coefficients follows from
the nonzero case. In the original equations choose any nonzero \(a_i\)
as pivot, permuting it to position \(0\), and hold the free entries
of \(f\) fixed. Solve successively for the dependent entries using
coefficients \(-a_j/a_0\). Perturb just the zero coefficients to nonzero
values. The finite recursion depends continuously on the coefficients
and recovers the given vector in the limit. The inequality follows
by continuity. Evaluating the cleared polynomial on \(\prod_i x_i=0\)
alone would lose the original inequality there.

\subsection{A covering by simplices}

The vertices of the ordered simplex are the vectors
\(V_j=(\one_{i\le j})_{0\le i<d}\), \(0\le j<d\).
Indeed the barycentric coordinates of \(x\) are \(x_j-x_{j+1}\) with
\(x_d=0\). For a current simplex let \(V_j\) denote its vertices
multiplied by one common positive integer. For every weak composition
\(\nu\) of \(g\) into \(d\) parts, form
\begin{equation}\label{eq:polycoeff}
 h_{\nu,s}=w_s[t^\nu]\prod_i\left(\sum_{j=0}^{d-1}V_{ji}t_j\right)^{s_i+1},
 \qquad
 A_\nu=D^{\mathsf T}\diag(h_{\nu,s})D .
\end{equation}
If every \(A_\nu\) is positive semidefinite then so is
\(\sum_\nu t^\nu A_\nu=G(\sum_j t_j V_j)\) for \(t_j\ge0\).
Homogeneity removes the common scale of the vertices.

If the test is inconclusive, bisect a longest edge, choosing the
lexicographically first pair of indices in a tie. Replace either endpoint
by the midpoint to obtain the two children. Together they cover the
parent, as seen by comparing the two barycentric coordinates of the
endpoints. Doubling all retained vertices and inserting the sum of the
two endpoints at the replaced vertex keeps the calculation integral.
The procedure is repeated on both children.

The integer calculation in \texttt{verify.py} runs over every group and
every coordinate permutation, with identical lists tested once. The
depth is the maximum number of bisections along a branch.
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
 \((d,k)\)&Lists&Order of \(A_\nu\)&Leaves&Depth&Matrices on leaves\\
\midrule
 \((3,2)\)&33&6 &899&10&\(13\,485\)\\
 \((4,4)\)&1 &45&266&18&\(31\,920\)\\
 \((4,5)\)&1 &63&3620&27&\(597\,300\)\\
\bottomrule
\end{tabular}
\end{center}
The counts use \(\binom{g+d-1}{d-1}\) coefficients on each leaf,
namely \(15\), \(120\) and \(165\).
The program builds \(D\) by the recursion and checks
its rows against every equation. It obtains~\eqref{eq:polycoeff} by
successive multiplication by linear forms, adding \(e_j\) to the
exponent of a monomial when multiplying by \(t_j\).

\subsection{Integer tests for the coefficient matrices}

If all \(h_{\nu,s}\ge0\) the matrix is a nonnegative sum of outer products.
For four rows we first reduce the test by eliminating the boundary
variables separately in each column. Fix \(\nu\), write
\(b_s=h_{\nu,s}\), and write \(y_s\) for the unknowns of the system
with all row coefficients equal to one. For a column \(\beta\) put
\[
  I_\beta=\{i:\beta_i=0\},\qquad
  l_\beta=\sum_{i\notin I_\beta} y_{\beta-e_i}.
\]
If \(I_\beta\ne\varnothing\), the boundary terms in this column have
sum \(-l_\beta\) and occur nowhere else. Their weights are nonnegative.
The least cost is \(c_\beta |l_\beta|^2\), where
\[
 c_\beta=\left(\sum_{i\in I_\beta}1/b_{\beta-e_i}\right)^{-1}
\]
if all these weights are positive, and \(c_\beta=0\) otherwise.
This follows by weighted Cauchy--Schwarz with equality for entries
proportional to the reciprocal weights, or by putting the entire sum
on a zero-weight site.

The remaining equations are \(l_\beta=0\) for \(I_\beta=\varnothing\).
Pivoting on row zero as before leaves \(20-1=19\) or \(35-4=31\)
free private variables. For the reduced form
\[
   \sum_{s\ {\rm private}} b_s |y_s|^2+
                \sum_{\beta:\,I_\beta\ne\varnothing} c_\beta |l_\beta|^2
\]
multiply by \(2^{64}\) and round each \(2^{64}c_\beta\) down to an
integer. This gives a lower bound as a quadratic form. A permutation
of the free variables keeps the elimination sparse. If this test is
inconclusive, test the full matrix \(2^{64}A_\nu\), which gives
a second sufficient test when rounding spoils a zero pivot.

In all tests the program forms the lower triangle, rejects negative
diagonal entries and removes a zero diagonal entry only if the complete
corresponding row is zero. For order six it uses fraction-free symmetric
elimination.
With last pivot \(a>0\), preceding column \(v\) and remaining principal
block \(F\), the new matrix is
\((aF-vv^{\mathsf T})/p\), where \(p\) is the previous positive pivot
(initially one). Each division is checked for zero remainder.
The update is a positive multiple of the Schur complement.
A zero pivot is allowed only on a zero row.

For either scaled four-row matrix the following sufficient test
keeps the integers small. At each step with last
pivot \(a>0\), use the integer matrix
\begin{equation}\label{eq:lower}
 F-\left\lfloor vv^{\mathsf T}/a\right\rfloor-r\Pi_v,\qquad
 r=\dim F,\qquad \Pi_v=\diag(\one_{v_i\ne0}),
\end{equation}
with entrywise floor. To see the direction of the bound, put
\(E_0=vv^{\mathsf T}/a-\lfloor vv^{\mathsf T}/a\rfloor\).
This symmetric matrix is supported on the coordinates of \(\Pi_v\).
Its absolute row sums are at most \(r\), so \(E_0\preceq r\Pi_v\).
Thus~\eqref{eq:lower} is a lower bound in semidefinite order on the
true Schur complement. A chain of positive pivots through the last
coordinate proves positivity of the original block by induction.
Failure on the full matrix calls for subdivision. All these operations use integers
of arbitrary precision. This proves~\eqref{eq:poly} on the covering
simplices, and hence~\eqref{eq:localeq}.
\end{proof}

\subsection{Repairing a row relation in the ambient space}\label{sec:repair}

\begin{proof}[Proof of the existence assertions in Theorem~\ref{thm:finite}]
Given \(\rank X<d\), take the local arrays in Lemma~\ref{lem:relation}.
In each group choose a retained pivot of modulus one. Keep the free
entries fixed and solve for the dependent entries as in
Lemma~\ref{lem:local}. At each level the change of a dependent entry
is at most \(d(E+\eta U)\) plus \(d-1\) times the largest change at
earlier levels. The pivot coordinate of \(\beta\) takes \(k+1\) values.
There is one dependent entry per column, so the norm \(s\) of the
concatenated correction satisfies
\begin{equation}\label{eq:repair}
 s\le \sqrt n\,d\sum_{j=0}^k(d-1)^j(E+\eta U)\le K_0(E+\eta U),
 \qquad K_0=\begin{cases}171&d=3,\\10^5&d=4.\end{cases}
\end{equation}
The squared multiplier \(nd^2(\sum_{j=0}^k(d-1)^j)^2\) is
\(29\,106\) for \(n=66\), \(4\,629\,940\,224\) for \(n=2184\),
\(2\,271\,111\,920\) for \(n=9695\) and \(2\,459\,688\,000\) for \(n=10\,500\).

The repaired arrays solve their separate local equations. They need
no consistency on shared labels because~\eqref{eq:count} is applied
to the arrays \emph{before} repair. Those arrays have concatenated norm
at most \(U\). The absolute change in the weighted form is therefore
at most \(2AUs+As^2\), where \(A=11\,000\ge\max_\lambda|w_\lambda|\).
By~\eqref{eq:localeq} the repaired form is nonnegative. Using
\eqref{eq:repair} in~\eqref{eq:form} yields
\[
 \bra XW\ket X\ge aU^2-2AK_0UE+bE^2,\qquad
 \begin{aligned}
 a&=\eps-2AK_0\eta-2AK_0^2\eta^2,\\
 b&=B-2AK_0^2 .
 \end{aligned}
\]
In fact \(a>9/1000\), \(b>9\cdot10^{23}\) and \(ab>(AK_0)^2\).
This gives strict positivity for nonzero \(X\). The ranks
in~\eqref{eq:sizes}, Lemma~\ref{lem:ppt} and the negative pairings
in Section~\ref{sec:finite} now give~\eqref{eq:goal} in all four examples
and in the three-row example throughout~\eqref{eq:family}.
\end{proof}

\begin{remark}[Chain lengths]
At degree four, rebuilding \(V,V^+,R,W\) with \(C=277\) instead of
\(300\) reduces the ranks of \(R,R^\Gamma\) from \(10\,545,42\,000\)
to \(9740,38\,780\). Both chains use the same local certificate.
At degree five, \(C=38\) gives positive total weight already at \(q=1\).
The pairing at \(q=1+10^{-6}\) is also positive, as one sees by
deleting a group and one boundary time from the coefficient sums.
This test concerns the displayed weights only.
\end{remark}

\subsection{A degree obstruction for the local test}

\begin{proposition}\label{prop:degree}
Use the labels of Section~\ref{sec:finite} for any \(d\ge3\) and
integers \(k,C\ge1\). Allow arbitrary real label weights, nonnegative
on the boundary. Suppose that in each group the inherited weights
satisfy~\eqref{eq:localeq} for every nonzero row relation.
If the witness~\eqref{eq:witness} has negative pairing with
the state~\eqref{eq:state}, then
\[
 k\ge \lceil d/2\rceil,\qquad
 n\ge\binom{d+\lceil d/2\rceil-1}{\lceil d/2\rceil}
    \ge 2^{\lceil d/2\rceil}.
\]
\end{proposition}
\begin{proof}
Suppose \(k<\lceil d/2\rceil\).
Randomly permute the \(d\) distinct \(d\)-th roots of unity to form
\(u=(u_0,\ldots,u_{d-1})\), uniformly over all permutations.
For a column \(\beta\) write \(J=\{i:\beta_i>0\}\), \(r=|J|\le k\).
Take all row coefficients equal to one. On private sites set
\(f_s=u^s\). The private entries of the column sum to
\(u^\beta\sum_{j\in J}u_j^{-1}\). Split the negative of this sum
equally among the \(d-r\) boundary entries. This solves all equations
at once since each boundary site is used only once in the group.
For \(i\ne j\), \(\mathbb E\,u_i^{-1}u_j=-1/(d-1)\) by the zero sum
of the roots. Thus the mean squared modulus of each boundary entry is
\[
 \frac{r-r(r-1)/(d-1)}{(d-r)^2}
 =\frac{r}{(d-1)(d-r)}
 \le\frac{k}{(d-1)(d-k)}\le\frac1{d+1} ,
\]
where the last step follows from \(2k\le d-1\).

Independently draw \(z\) as in~\eqref{eq:moment}. Replacing \(f_s\)
by \(z^s f_s\) and the row coefficients by \(z_i\) multiplies each
equation by \(z^\beta\). Average~\eqref{eq:localeq} over both choices
and sum over groups. Each private label contributes exactly
\(w_\lambda q^{2m_\lambda}\). Each boundary label contributes at
most this much since it occurs at most \(d\) times and has nonnegative
weight. Hence \(\sum_\lambda w_\lambda q^{2m_\lambda}\ge0\),
contradicting~\eqref{eq:pair}. The column bound follows from
\eqref{eq:sizes} since \(1+(d-1)/j\ge2\) for
\(1\le j\le\lceil d/2\rceil\).
\end{proof}

This obstruction applies to the separate local tests for all \(T,q>1\).
For large \(T\) we can rule out maximal Schmidt number directly.

\section{Excluding maximal Schmidt number on shifted simplices}\label{sec:minimum}

Keep the labels of Section~\ref{sec:finite}. In this section \(h_\lambda\)
denotes a fixed moment weight, not a coordinate of a test vector. Put
\[
 h_\lambda=q^{2m_\lambda},\qquad D_h=\diag(h_\lambda),\qquad
 L_k=\sum_{j=0}^k(d-1)^j.
\]
We will prove the following statement and the family minimum in
Theorem~\ref{thm:finite} by the same separation argument.

\begin{proposition}\label{prop:small}
Let \(d\ge3\), \(1\le k<\lceil d/2\rceil\), \(C\ge1\) be integers
and \(q,T>1\). If
\[
                 \sqrt T\ge12d^3 L_k\sqrt{dn/C}\,\Tr D_h ,
\]
then the operator \(R\) of~\eqref{eq:state} satisfies \(\SN(R)\le d-1\).
\end{proposition}

The degree bound is specific to this family. For three rows we will
also exclude all \(k,C\ge1\) with \(n=C\binom{k+2}{2}<66\) under
\eqref{eq:family}. Failing to find weights in~\eqref{eq:witness} would
give no such conclusion. We must test every Hermitian separator,
including its entries between distinct groups.

\subsection{Separation in the space of labels}

For general \(d\ge3\) it suffices to show
\begin{equation}\label{eq:cone}
 D_h\in\operatorname{cone}\{uu^*:u\in\C^{\Lset},\ \rank(Vu)<d\}.
\end{equation}
Indeed applying \(V\) and \(V^*\) then gives the required decomposition
of \(R\). This cone is closed. Its trace-one base is the convex hull
of the compact set of generators with \(\norm u=1\), since the rank
condition is closed. A convergent sequence in the cone has bounded
traces, so compactness of the base gives the claim.

By separation it suffices to prove \(\Tr(HD_h)\ge0\) for every
Hermitian \(H\) of operator norm one satisfying
\begin{equation}\label{eq:separator}
 u^*Hu\ge0\quad\text{if }\rank(Vu)<d.
\end{equation}
Fix such an \(H\). Put \(K=H+\tau I\) with \(0<\tau<1\).
When \(C\ge2\) require
\begin{equation}\label{eq:perturb}
           e=2d L_k/\sqrt T,\qquad 2e+e^2<\tau .
\end{equation}
Write \(K_{S,S'}\) for a submatrix and \(K_S=K_{S,S}\).
Each label occurs in an interval of groups. A test in one group
cannot see a matrix entry between labels with disjoint intervals.
To control such entries we will test the two nearest endpoints together.
Let \(Y_c\) be the private labels in group \(c\) and \(Z_t\) the boundary
labels at time \(t\). Put
\[
 \begin{aligned}
 S_c&=Y_c\cup\bigcup_{i=0}^{d-1} Z_{c+i},\\
 A_c&=Y_c\cup Z_c\cup Z_{c+1},\qquad
 B_c=Y_c\cup Z_{c+d-2}\cup Z_{c+d-1}.
 \end{aligned}
\]
We will bound \(K\) by the traces of \(K_{S_c}\), then compare \(D_h\)
with sums of squared coordinates of local solutions.

\subsection{Testing one or two groups}

Write the local system as
\begin{equation}\label{eq:triple}
               \sum_{i=0}^{d-1} a_i f_{\beta-e_i}=0
                      \qquad(\beta\in\Pset_d(k)).
\end{equation}
Extend vectors by zero off the indicated labels. For each fixed choice
of coefficients we claim that \(K\) is nonnegative on the following
solution subspaces.

\paragraph{One group.}
In group \(c\) fix \(a\in\C^d\) of maximum modulus one.
Test all vectors supported on \(S_c\) satisfying
\eqref{eq:triple}. Impose only row \(0\) in earlier groups and only
row \(d-1\) in later groups. Their boundary times are strictly below
\(c\) and strictly above \(c+d-1\), respectively. Thus every test
vector solves the simultaneous system.

\paragraph{\texorpdfstring{T\kern0.04em wo groups.}{Two groups.}}
Fix \(c<b\) and unit scalars \(\lambda,\mu\). In group \(c\) take coefficients
\(1,\lambda\) on rows \(0,1\) and in group \(b\) take \(1,\mu\) on rows
\(d-2,d-1\). Other coefficients in these groups are zero.
Test every linear combination of a solution on \(A_c\) and a solution
on \(B_b\) of the respective equations. Use only row \(0\) before \(c\),
row \(1\) strictly between the groups and row \(d-1\) after \(b\).
The selected groups read boundary times \(c,c+1\) and \(b+d-2,b+d-1\).
The intervening groups read \(c+2,\ldots,b\), an empty list if \(b=c+1\).
The active labels in different groups are disjoint in both systems.

\paragraph{Approximation by an actual row relation.}
Let \(F_0\) be the joint equation matrix for either test. We may choose
an overall unit phase for each group. For the first test form \(a'\)
by raising every modulus below \(T^{-1/2}\) to \(T^{-1/2}\), preserving
each nonzero phase and using phase one at zero. Take
\(\xi_i=a'_i T^{-ci}\). For the second test take
\[
 \xi_0=1,\quad \xi_1=\lambda T^{-c},\quad
 \xi_{d-2}=\xi_1 T^{-(d-3)(b-1/2)},\quad
 \xi_{d-1}=\mu T^{-b}\xi_{d-2},
\]
setting unspecified entries to zero. For \(d=3\) the two prescriptions
for \(\xi_1\) agree.
Let \(F\) be the actual equations for the relation \(\xi\) on \(Vu\),
divided in group \(r\) by \(\max_i|\xi_i|T^{ri}\).
In the first test, outside group \(c\) the extreme row \(i\) has
\(|a'_i|\ge T^{-1/2}\) before the power scaling and gains a factor
at least \(T\) over every competitor. The other normalized moduli are
at most \(T^{-1/2}\). In the second test the successive modulus ratios
on the displayed rows are
\[
               T^{r-c},\quad T^{(d-3)(r-b+1/2)},\quad T^{r-b}.
\]
The middle ratio is redundant for \(d=3\). Otherwise it switches
dominance from row \(1\) to row \(d-2\) between \(b-1\) and \(b\).
These ratios realize the required ties and suppress every unwanted
term to at most \(T^{-1/2}\).

Each equation has at most \(d\) positions and each label occurs at
most \(d\) times. The row and column sum bounds give
\(\norm{F-F_0}\le d/\sqrt T\) in operator norm. When \(C=1\) we can
take \(F=F_0\), using \(\xi=a\), so the claim follows immediately.

For \(C\ge2\) take in each group a pivot of modulus one, divide by it
and set the free active entries to zero. Indexed by the columns, the resulting
system is \(I+S\). Each other row contributes a partial coordinate
shift of norm at most one times a coefficient of modulus at most one.
Each shift reads a strictly larger pivot coordinate of \(\beta\), so
\(S^{k+1}=0\). The finite geometric inverse has norm at most \(L_k\).
The active labels are disjoint between groups, giving a joint right
inverse \(L\) of \(F_0\) with \(\norm L\le L_k\).
Thus \(\norm{FL-I}\le e/2<1/2\) and \(\norm{(FL)^{-1}}\le2\).
For a unit vector \(u\in\ker F_0\) the correction
\[
 u'=u-L(FL)^{-1}Fu\in\ker F,\qquad \norm{u'-u}\le e
\]
uses \(Fu=(F-F_0)u\). Hence \(\rank(Vu')<d\) and
\(u^*Hu\ge-(2e+e^2)>-\tau\) by~\eqref{eq:separator}.
This proves the claimed nonnegativity of \(K\).
In particular \(K_{\lambda\lambda}\ge0\) at every boundary label.
In one group containing it, omit the unique row that reads it and
test its coordinate vector.

\subsection{Characters control all matrix entries}

For a fixed group \(c\), use the vectors \(p(z)_s=z^s\) on \(S_c\).
Any two with nonzero coordinates \(z_i\) admit a common relation
\eqref{eq:triple}. Indeed the condition for one vector is
\(\sum_i a_i z_i^{-1}=0\), so there are at most two homogeneous
equations in \(d\ge3\) unknowns. The one-group test therefore makes \(K\)
nonnegative on the span of the two vectors.

With \(z\) as in~\eqref{eq:moment}, the second moment on \(S_c\)
is \(D_c=(D_h)_{S_c}\). With just uniform phases it is \(I\).
Apply~\eqref{eq:frame} to both measures. Writing
\(t_c=\Tr K_{S_c}\) and \(t_c^h=\Tr(K_{S_c}D_c)\), we get
\begin{equation}\label{eq:localtrace}
 \norm{K_{S_c}}_F\le t_c,\qquad
 \norm{K_{S_c}}_F\le\norm{D_c^{1/2}K_{S_c}D_c^{1/2}}_F\le t_c^h,
\end{equation}
since \(h_\lambda\ge1\). In particular
\(h_\lambda|K_{\lambda\lambda}|\le t_c^h\) on \(S_c\).
For the phase measure one may equivalently take \(z_0=1\) and
independent uniform \((k+2)\)-th roots of unity for \(z_1,\ldots,z_{d-1}\).
Indeed \(s_i\in[-1,k]\) are determined by their residues modulo
\(k+2\) for \(i\ge1\), and \(s_0=k-1-\sum_{i\ge1}s_i\).

For \(c<b\), restrict one unit-modulus character to \(A_c\) and an
independent one to \(B_b\). Each active row retains all its sites, so
the first character admits a relation on rows \(0,1\), and the second
on rows \(d-2,d-1\), with both coefficients of modulus one.
The two-group test and the same averaging give
\[
 \norm{K_{A_c,B_b}}_F^2
       \le\Tr K_{A_c}\Tr K_{B_b}\le t_ct_b .
\]
Each restricted trace is nonnegative by averaging the individual tests.
The omitted diagonals are nonnegative boundary entries.

These submatrices, their adjoints and the local compressions cover
every pair of labels. A private label occurs in a single group and a
boundary label of time \(t\) occurs on the integer interval
\([\max(0,t-d+1),\min(C-1,t)]\). Intersecting intervals give a local
pair. For disjoint ordered intervals take the last group \(c\) of the
earlier interval and the first group \(b\) of the later one.
Since \(c<b\), we have \(c<C-1\) and \(b>0\), so neither endpoint is
clipped by the chain. A boundary label ending at \(c\) has time \(c\)
and row \(0\); one starting at \(b\) has time \(b+d-1\) and row \(d-1\).
The pair is therefore in \(A_c\times B_b\).
Summing squares, allowing overlap, gives
\begin{equation}\label{eq:whole}
 \norm K_F^2\le\sum_c t_c^2+2\sum_{c<b}t_ct_b
             =\left(\sum_c t_c\right)^2 .
\end{equation}

\subsection{The low-degree case}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Take \(\tau=6dL_k/\sqrt T\le1/(2d^2\sqrt{dn/C}\,\Tr D_h)<1/2\).
Thus \(e=\tau/3\) meets~\eqref{eq:perturb}.
Apply the one-group test to the random solutions in the proof of
Proposition~\ref{prop:degree}, including the factors \(z^s\).
Averaging removes all off-diagonal terms by~\eqref{eq:moment}.
Summing over groups gives
\[
       \sum_\lambda h_\lambda P_\lambda K_{\lambda\lambda}\ge0,
\]
where \(P_\lambda=1\) on private labels and
\(0\le P_\lambda\le d/(d+1)\) on boundary labels.
Set \(\delta=1/d^2\). The remainder
\(1-(1-\delta)P_\lambda\) is \(\delta\) on private labels and at
least \(d\delta\) on boundary labels. The latter have nonnegative
diagonal entries and at most \(d\) occurrences. Consequently
\[
 \Tr(KD_h)\ge\delta\sum_c t_c^h
 \ge\frac{\delta}{\sqrt{dn/C}}\sum_c t_c
 \ge\frac{1-\tau}{d^2\sqrt{dn/C}} .
\]
Indeed \(t_c\le\sqrt{|S_c|}\norm{K_{S_c}}_F\le\sqrt{dn/C}\,t_c^h\)
by~\eqref{eq:localtrace} since a group has \(dn/C\) positions.
Equation~\eqref{eq:whole} and \(\norm K_F\ge1-\tau\) give the last step.
Subtracting \(\tau\Tr D_h\) still leaves a strictly positive number.
This proves~\eqref{eq:cone}.
\end{proof}

\subsection{The three-row minimum}

\begin{proof}[Proof of minimality in Theorem~\ref{thm:finite}]
Now take \(d=3\), \(n<66\) and parameters as in~\eqref{eq:family}.
We have \(k\le9\), and if \(C\ge2\) then \(k\le6\), \(L_k\le127\)
and \(e\le 2\cdot127\cdot3\cdot10^{-10}\).
Thus \(\tau=2\cdot10^{-7}\) satisfies~\eqref{eq:perturb} when required.
To compare the two traces, note that \(m_\lambda\le82\) and
\[
  1\le h_\lambda\le q^{164}\le(1-164\cdot0.000199)^{-1}
       <1+1/28.
\]
As \(|S_c|\le3n\le195<14^2\), Cauchy--Schwarz gives
\[
 |t_c^h-t_c|\le\norm{D_c-I}_F\norm{K_{S_c}}_F\le t_c/2 .
\]

\subsection{Rational diagonal certificates}

For each solution \(f\) of~\eqref{eq:triple} with a nonzero triple,
replace \(f_s\) by \(z^s f_s\) and \(a_i\) by \(z_i a_i\). Every
equation is multiplied by \(z^\beta\). The new triple can be normalized
even if some moduli are arbitrarily small. Applying the one-group
test and averaging by~\eqref{eq:moment} gives
\[
             \sum_{s\in S_c} h_s |f_s|^2 K_{ss}\ge0 ,
\]
identifying sites with their labels. Thus a single list of rational
solutions works for an interval of \(q\). We call the squared moduli
of a solution, times a positive rational multiplier, a profile.

For \(C=1\), \eqref{eq:localtrace} gives
\(\Tr(KD_h)=t_0^h\ge\norm K_F\ge1-\tau\). No profiles are needed.

Suppose now that \(C\ge2\), so \(k\le6\).
Let \(P_\lambda\) be the sum of the profile entries at global label
\(\lambda\). We have \(\sum_\lambda h_\lambda P_\lambda
K_{\lambda\lambda}\ge0\). Put \(\rho=1/1500\) for the remainder of this
proof. We use profiles satisfying
\begin{equation}\label{eq:profile}
 \begin{aligned}
 \sum_{\lambda\in Y_c}
   |1-(1-\rho)P_\lambda-\rho|&<\rho/2
          &&\text{for every group }c,\\
 1-(1-\rho)P_\lambda&\ge3\rho
          &&\text{for every boundary label }\lambda .
 \end{aligned}
\end{equation}
For the longest chain at each degree the last two columns bound,
respectively, the largest private error sum and the smallest boundary
remainder in~\eqref{eq:profile}, both divided by \(\rho\).
\begin{center}
\begin{tabular}{@{}rrlrr@{}}
\toprule
 \(k\)&Max.\ \(C\)&Before reflection&Error bound&Lower bound\\
\midrule
 1&21&One per group&0&375\\
 2&10&32&0.009&13\\
 3&6 &33&0.054&3.32\\
 4&4 &32&0.180&32\\
 5&3 &33&0.450&104\\
 6&2 &Eighteen per group&0&30\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Degrees one and six.}
For \(k=1\) take \(a=(1,1,1)\), the private entry \(1\) and every
boundary entry \(-1/2\). For \(k=6\) omit row \(j\), setting \(a_j=0\)
and the other two coefficients to one. For each \(j=0,1,2\) and
\(h=0,\ldots,5\) use
\[
 f_s=\one_{\{s_j=h\}}(-1)^{s_{(j+1)\bmod3}},\qquad
 \text{profile multiplier } \frac{49}{100}-\frac{47h}{500}.
\]
The two active entries cancel on the indicated line and both vanish
elsewhere. All multipliers are positive.

\paragraph{Degrees two through five.}
The \(130\) integer rows in \texttt{PROFILES} in \texttt{verify.py}
encode the remaining solutions. Each row begins with the group \(c\)
and three nonnegative integers giving \(a\). Its largest entry among the
three coefficients is between \(1\) and \(16\). Choose the first largest
coefficient as pivot. List private sites in decreasing lexicographic
order, followed by boundary sites ordered by missing row \(i\) and
then by decreasing lexicographic order of \(\beta\). Discard the
dependent sites \(\beta-e_{\rm pivot}\). The remaining integers in the
data row, divided by \(10^9\), are the values on the free sites in this
order. Recover each dependent value by~\eqref{eq:triple} in decreasing
pivot coordinate of \(\beta\). Also take the reflection of this solution,
replacing \(c\) by \(C-1-c\) and reversing the three coordinates of the
sites and coefficients. This preserves the equations. Use multiplier
one for each encoded solution and each reflection.

For a shorter chain, first reflect in the \emph{longest} chain and
only then restrict the full list to the required prefix. Private masses
there are unchanged and each boundary mass can only decrease.
The program checks the local equations
and both inequalities of~\eqref{eq:profile} over the rationals.
The nine degrees have largest group counts \(21,10,6,4,3,2,1,1,1\),
respectively, giving \(49\) pairs in total. Degree ten already needs
\(66\) columns.

\paragraph{The trace bound.}

Subtracting \((1-\rho)h_\lambda P_\lambda\) from \(h_\lambda\) can
only decrease the pairing with \(K\) in aggregate. On the boundary
the remaining weight is at least \(3\rho h_\lambda\), enough for
\(\rho h_\lambda\) per occurrence, since each boundary label occurs
at most three times and its diagonal is nonnegative. On \(Y_c\)
the error relative to \(\rho h_\lambda\) contributes at most
\((\rho/2)t_c^h\) by~\eqref{eq:profile} and~\eqref{eq:localtrace}.
Consequently, using~\eqref{eq:whole},
\[
 \Tr(KD_h)\ge\frac{\rho}{2}\sum_c t_c^h
 \ge\frac{\rho}{4}\sum_c t_c\ge\frac{\norm K_F}{6000}
 \ge\frac{1-\tau}{6000}.
\]
For \(C=1\) we obtained the stronger bound \(1-\tau\).
Since \(\Tr D_h<390\),
\[
 \Tr(HD_h)\ge\frac{1-\tau}{6000}-\tau\Tr D_h
             >\frac{1-\tau}{6000}-390\tau>\frac1{12000}.
\]
Thus~\eqref{eq:cone} holds for all smaller chains. In fact it still
holds with \(D_h\) replaced by \(D_h+E\) for every Hermitian \(E\)
of trace norm at most \(1/12000\), by trace-norm duality.
This margin is in label space, before applying \(V\).
The example \(k=2,C=11\) attains Schmidt number three at \(n=66\)
for the same \(q,T\). This proves the claimed family minimum.
\end{proof}

\section{Scope of the finite verification}\label{sec:verification}

For each rational example \texttt{verify.py} reconstructs the supports
of \(V\), checks the entries of \(R^\Gamma\) and verifies the bounds in
Lemmas~\ref{lem:ppt} and~\ref{lem:relation} and Section~\ref{sec:repair}.
It recomputes the pairing by label type and checks
\(100g_\lambda^2Wv_\lambda=(100w_\lambda+1)g_\lambda v_\lambda\)
as a polynomial identity in \(T\).

Permutation symmetry of \(\Pset_d(k)\) gives an independent trace formula,
\begin{equation}\label{eq:trace}
 \Tr R=
 \left(\sum_{\beta\in\Pset_d(k)}q^{2\norm{\beta-e_0}^2}\right)
 \left(C+\sum_{i=1}^{d-1}\frac{T^{2iC}-1}{T^{2i}-1}\right).
\end{equation}
After clearing denominators with \(10^{12(k^2+1)}\), the program compares
\eqref{eq:trace} with Horner evaluation of the support polynomial in \(T\).
It checks the coefficient matrices in Section~\ref{sec:local} and the
profiles in Section~\ref{sec:minimum} by exact arithmetic. The proofs
above extend these checks to complex row relations, the ambient space
and the full range~\eqref{eq:family}.

Theorem~\ref{thm:all} and Propositions~\ref{prop:degree} and~\ref{prop:small}
do not depend on the program. For the box construction it checks only
selected scalar estimates and the cyclic indexing on three small boxes.

\section{The attainable pairs}\label{sec:pairs}

\begin{samepage}
\begin{corollary}\label{cor:pairs}
Fix \(d\ge3\) and let \(N(d)\) be any threshold in
Theorem~\ref{thm:all} or~\ref{thm:finite}. For \(n\ge2N(d)\) the
possible pairs \((\SN(\rho),\SN(\rho^\Gamma))\) of a PPT state on
\(\C^d\otimes\C^n\) are exactly
\[
                  \{(1,1)\}\ \cup\ \{2,\ldots,d\}^2 .
\]
Every pair is attained by a rational state with both operators
positive definite. The pairs \((r,2)\) and \((2,r)\), \(2\le r\le d\),
already occur for \(n\ge N(d)\).
\end{corollary}
\end{samepage}
\begin{proof}
Choose a rational state \(\rho\) of pair \((d,2)\) on
\(\C^d\otimes\C^{N(d)}\) with \(\rho,\rho^\Gamma\succ0\), as in
Theorem~\ref{thm:all} or~\ref{thm:finite}. For \(2\le r\le d\), let \(A\)
be the compression to the first \(r\) rows. Then \(\SN(A)=r\), trivially
for \(r=d\) and otherwise by the projection bound of Chen, Yang and
Tang~\cite[Lemma~15(i),(iii)]{CYT}.

To see the latter directly, write \(\rho\) in blocks
\(\left(\begin{smallmatrix}A&B\\B^*&D\end{smallmatrix}\right)\)
with \(A\succ0\). In a decomposition of \(A\), extend each vector \(x\)
to \((x,B^*A^{-1}x)\). This adds at most \(d-r\) to its Schmidt rank
and leaves only the positive Schur complement \(D-B^*A^{-1}B\) on
the added rows. Thus \(\SN(A)<r\) would imply \(\SN(\rho)<d\).
Coordinate compression commutes with partial transposition, so
\(\SN(A^\Gamma)\le2\). Entanglement forces equality.

Include the \(r\) rows back into the common first factor \(\C^d\) by
the coordinate isometry. Projection recovers \(A\), so the resulting
rational operator \(A_r\) still has pair \((r,2)\). For \(n\ge N(d)\)
pad the second factor with zeros to obtain this pair, or transpose
the first factor to obtain \((2,r)\).

For \(n\ge2N(d)\) place \(A_r\) and \(A_s^\Gamma\) on disjoint blocks of
\(N(d)\) coordinates of the second factor, padding any unused coordinates
with zeros. A local direct sum has Schmidt number equal to the maximum
of the two Schmidt numbers: concatenate decompositions for the upper
bound and project onto each block for the lower bound. Applying this
also after partial transposition gives \((r,s)\).

In either construction add \(tI\) and normalize. The identity is
separable, so neither number increases. Since the lower Schmidt-number
cones are closed, a single sufficiently small rational \(t>0\) preserves
both numbers and makes both operators positive definite. The trace is
rational. Finally the normalized identity realizes \((1,1)\), and
separability is preserved in both directions by partial transposition.
\end{proof}

\section*{Formalization}
The companion archive
\nolinkurl{ppt-maximal-schmidt-all-dimensions-lean4-v111.tar.gz}
contains the Lean 4 proofs. Its root module \texttt{PptMaxSchmidt.lean}
exports the results in the namespace \texttt{PptMaxSchmidt}.

\begingroup
\urlstyle{tt}
Theorems~\ref{thm:all} and~\ref{thm:finite} correspond to
\nolinkurl{theorem_all} and \nolinkurl{theorem_finite}.
The two rows of the latter's table are proved in
\nolinkurl{theorem_finite_table_3_66} and \nolinkurl{theorem_finite_table_4_2184}.
The degree-four examples are in \nolinkurl{theorem_finite_table_4_deg4}.
\nolinkurl{finite_3_66_family} and \nolinkurl{theorem_three_row_minimum}
give the three-row construction and its minimality.

Lemmas~\ref{lem:ball}--\ref{lem:box} correspond, in order, to
\nolinkurl{lemma_ball}, \nolinkurl{lemma_ppt},
\nolinkurl{SharingConfig.lemma_relation} and \nolinkurl{lemma_box}.
For Lemma~\ref{lem:local}, \nolinkurl{lemma_local_32}, \nolinkurl{lemma_local_44}
and \nolinkurl{lemma_local_45} use integer sum-of-squares certificates
for \((d,k)=(3,2),(4,4),(4,5)\), respectively. The Python program
\texttt{verify.py} instead checks the finite subdivision in
Section~\ref{sec:local}. Neither the program nor the remarks are formalized.

Propositions~\ref{prop:degree} and~\ref{prop:small} are
\nolinkurl{proposition_degree} and \nolinkurl{proposition_small_degree}.
For Corollary~\ref{cor:pairs}, \nolinkurl{corollary_pairs} takes the seed
as a hypothesis. The specializations \nolinkurl{corollary_pairs_theorem_all},
\nolinkurl{corollary_pairs_3} and \nolinkurl{corollary_pairs_4} supply it
at the general threshold, at \(66\) and at \(2184\), respectively.
\endgroup

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}